\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm,top=24mm,bottom=26mm,footskip=13mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={A counterexample to the Hahn--Banach property for factor states},
  pdfauthor={Roberto Longo},
  pdfsubject={Factor state extensions of nonseparable C*-algebras}
}

\newtheorem*{theorem}{Theorem}
\newtheorem*{lemma}{Lemma}
\newcommand{\C}{\mathbb C}
\newcommand{\II}{\mathrm{II}}
\newcommand{\one}{\mathbf 1}
\newcommand{\heading}[1]{\par\medskip\noindent{\large\bfseries #1}\par\nobreak\smallskip\noindent\ignorespaces}
\begin{document}

\begin{center}
  {\LARGE\bfseries A counterexample to the Hahn--Banach\\[3pt]
   property for factor states\par}
  \vspace{10pt}
  {\large Roberto Longo\par}
  \vspace{3pt}
  {\small Department of Mathematics, University of Rome Tor Vergata\par}
  \vspace{5pt}
  {\small 23 December 2026\par}
\end{center}

\begin{abstract}
Using the parity characters of a free group on uncountably many
generators, we construct a unital inclusion \(A\subset B\) of
nonseparable \(C^*\)-algebras and a faithful tracial factor state of
\(A\). Every extension of this state to \(B\) generates a von Neumann
algebra with nontrivial centre.
\end{abstract}

A state \(\varphi\) of a \(C^*\)-algebra \(A\) is a \emph{factor state}
if \(\pi_\varphi(A)''\) is a factor, where \(\pi_\varphi\) is its GNS
representation. For a unital inclusion \(A\subset B\) with \(A\)
separable, it follows from the independent work of Longo~\cite{Longo}
and Popa~\cite{Popa} that every factor state of \(A\) extends to a
factor state of \(B\). We show that separability cannot be omitted.

\begin{theorem}
There exist a unital inclusion \(A\subset B\) of nonseparable
\(C^*\)-algebras and a faithful tracial factor state \(\tau\) of type
\(\II_1\) on \(A\) such that \(\tau\) admits no factor state extension to \(B\).
\end{theorem}

\heading{The inclusion and the trace}
Let \(\Gamma=\mathbb F_I\) be the free group on generators \(s_i\),
\(i\in I\), with \(I\) uncountable. Write \(\lambda\) for the left regular
representation on \(\ell^2(\Gamma)\) and identify \(\ell^\infty(\Gamma)\)
with the diagonal algebra. For \(g\in\Gamma\), let \(n_i(g)\) count the
occurrences of \(s_i\) or \(s_i^{-1}\) in the reduced word for \(g\).
Cancellation preserves parity, so \(d_i(g)=(-1)^{n_i(g)}\) defines a
character. Regard \(d_i\) also as a diagonal unitary. Set
\[
 D=C^*(d_i:i\in I),\qquad
 A=C^*(D,\lambda(\Gamma)),\qquad
 B=C^*(\ell^\infty(\Gamma),\lambda(\Gamma)).
\]
Both algebras are nonseparable since \(\|d_i-d_j\|=2\) for \(i\ne j\).
The map \(g\mapsto(d_i(g))_{i\in I}\) has dense range in
\(K=\{-1,1\}^I\), since every finite sign pattern occurs. Thus
\(D\simeq C(K)\). The diagonal expectation \(E(x)(g)=\langle\delta_g,x\delta_g\rangle\)
is faithful, since \(E(x^*x)(g)=\|x\delta_g\|^2\). It maps \(A\)
onto \(D\), as \(E(f\lambda_g)=\delta_{g,1}f\) for \(f\in D\).
Composing \(E|_A\) with integration against Haar probability measure
on \(K\) gives a faithful state \(\tau\). For finite \(F\subset I\) put
\(d_F=\prod_{i\in F}d_i\), with \(d_\varnothing=1\). Then
\begin{equation}\label{eq:trace}
 \tau(d_F\lambda_g)=\delta_{F,\varnothing}\delta_{g,1},
 \qquad
 \lambda_h d_F\lambda_h^*=d_F(h)d_F .
\end{equation}
The value of \(\tau\) on \((d_F\lambda_g)(d_L\lambda_h)\) vanishes
in either order unless \(F=L\) and \(h=g^{-1}\), in which case both
values equal \(d_F(g)\). Since the monomials span a dense subalgebra
of \(A\), the state \(\tau\) is tracial.

Let \(\Omega\) be the trace vector in \(L^2(A,\tau)\). By
\eqref{eq:trace}, the vectors \(d_F\lambda_g\Omega\) form an orthonormal
basis. Conjugation by \(\lambda_h\) acts unitarily on this space by
\[
  d_F\lambda_g\Omega\ \longmapsto\
     d_F(h)\,d_F\lambda_{hgh^{-1}}\Omega .
\]
For \(z\in Z(\pi_\tau(A)'')\), each such unitary fixes \(z\Omega\).
Thus, for fixed \(F\), the coefficients of \(z\Omega\) have constant
modulus on each conjugacy class of \(g\). Every \(g\ne1\) has infinitely
many conjugates, as one sees by conjugating by generators absent from
its reduced word. Square summability therefore leaves only \(g=1\).
For \(F\ne\varnothing\), conjugating by \(\lambda_{s_i}\) with \(i\in F\)
changes the sign of \(d_F\), so this coefficient also vanishes.
Thus \(z\Omega\in\C\Omega\). By centrality and cyclicity,
\(z\) is scalar. The resulting infinite-dimensional finite factor
is of type \(\II_1\).

\newpage
\heading{The obstruction to a factorial extension}
The parity projections \(e_i=(1+d_i)/2\) satisfy
\(\tau(e_i)=1/2\) for every \(i\in I\). The following restriction on factor
states of \(B\) will rule out a factorial extension.

\begin{lemma}
For every factor state \(\psi\) of \(B\), there is a countable set
\(J\subset I\) such that
\[
                  \psi(e_i)\in\{0,1\}\qquad(i\in I\setminus J).
\]
\end{lemma}

\begin{proof}
Begin with an arbitrary state \(\psi\) of \(B\). Let
\((\pi,H,\xi)\) be its GNS triple and set \(M=\pi(B)''\).
For \(i\in I\) and \(n\ge1\), let \(p_{i,n}\in\ell^\infty(\Gamma)\)
be the characteristic function of the words having a letter
\(s_i^{\pm1}\) among their first \(n\) letters, using the whole word
if its length is less than \(n\). For each finite \(F\subset I\),
\[
                       \sum_{i\in F}p_{i,n}\le n\one .
\]
For fixed \(n\) and \(m\ge1\), at most \(nm\) indices satisfy
\(\psi(p_{i,n})\ge1/m\). Hence the set
\[
       J=\bigcup_{n\ge1}\{i\in I:\psi(p_{i,n})>0\}
\]
is countable. Fix \(i\notin J\) and form the projection
\[
        q=\bigwedge_{n\ge1}\bigl(1-\pi(p_{i,n})\bigr)\in M .
\]
Each \(\pi(p_{i,n})\) annihilates \(\xi\), so \(q\xi=\xi\).
The meet is taken in \(M\) after applying \(\pi\). This requires
no normality of \(\pi\) on the diagonal algebra.

Suppose that the reduced word for \(g\) contains \(s_i^{\pm1}\) and
let \(k=|g|\). We claim that
\begin{equation}\label{eq:cancel}
           (1-p_{i,k})\lambda_g(1-p_{i,k})=0 .
\end{equation}
Indeed, for \(h\in\Gamma\), reduction of \(gh\) cancels a suffix
of \(g\) against a prefix of \(h\). A chosen occurrence of \(s_i^{\pm1}\)
in \(g\) either survives among the first \(k\) letters of \(gh\) or
cancels against a letter among the first \(k\) letters of \(h\).
Thus \(p_{i,k}(gh)=1\) or \(p_{i,k}(h)=1\), proving \eqref{eq:cancel}.

It follows that \(q\pi(\lambda_g)q=0\) whenever \(g\) contains
\(s_i^{\pm1}\). All remaining \(\lambda_g\) commute with \(e_i\).
Since \(q\) commutes with \(\pi(\ell^\infty(\Gamma))\), the projection
\(q\pi(e_i)\) commutes with every \(q\pi(f\lambda_g)q\),
\(f\in\ell^\infty(\Gamma)\). These operators span a weakly dense
subspace of \(qMq\), since left translations normalize the diagonal
algebra. Consequently
\[
           q\pi(e_i)\in Z(qMq),\qquad
           \langle\xi,q\pi(e_i)\xi\rangle=\psi(e_i).
\]
If \(\psi\) is factorial, the nonzero corner \(qMq\) is a factor.
Its central projection \(q\pi(e_i)\) is therefore \(0\) or \(q\),
which proves the assertion.
\end{proof}

\begin{proof}[Conclusion of the proof of the theorem]
An extension of \(\tau\) takes the value \(1/2\) on every \(e_i\).
Since \(I\) is uncountable, the lemma shows that no such extension
is factorial.
\end{proof}

\medskip
\noindent{\small\textit{Acknowledgement.}
ChatGPT assisted with the construction of the counterexample and
the preparation of this note under the author's guidance.\par}

\begingroup
\small
\renewcommand{\refname}
\endgroup

\end{document}